\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=23.2cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={A sharp density threshold for fractal uncertainty on nonconsecutive porous scales},
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdfsubject={Mathematics},
  pdfkeywords={Fractal uncertainty principle, line porosity, global dyadic scales, weighted continuation, Fourier transform}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Fractal uncertainty on nonconsecutive porous scales]{A sharp density threshold for fractal uncertainty on nonconsecutive porous scales}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}

\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf1}

\begin{document}
\begin{abstract}
Building on Badalucco and Franchi's single-scale continuation theorem, we prove that physical ball-porosity and frequency line-porosity at arbitrary global dyadic-scale densities \(a,b\) give uniform fractal uncertainty power decay whenever \(a+b>1\), and exhibit reciprocal-radius balls with a fixed positive norm ratio whenever \(a+b\le1\). The quantitative refinement iterates weighted continuation for one fixed input and uses the actual weighted mass of partially populated hole cells.
\end{abstract}
\maketitle

\section{Introduction}
Use the Fourier convention \(\widehat f(\xi)=\int f(x)e^{-2\pi i x\cdot\xi}\,dx\). For \(E\subset\R^d\), say that \(E\) is \(\nu\)-porous on balls at scale \(R\) if every Euclidean ball of diameter \(R\) contains a ball of radius \(\nu R\) disjoint from \(E\). It is \(\nu\)-porous on lines at scale \(R\) if, in addition, for each prescribed diameter of the original ball the center of the hole can be chosen on that diameter. Thus the condition is global over all positions and, for line porosity, all directions. We may decrease the porosity constant if needed, and use \(0<\nu<1/4\).

For integer \(N\ge1\) put \(h_N=2^{-N}\). Let \(X,Y\subset\R^d\) be measurable, and choose arbitrary good-scale index sets \(A,B\subset\{0,\dots,N-1\}\) such that
\begin{equation}\label{eq:good}
 \begin{split}
 i\in A&\ \Longrightarrow\ X\text{ is }\nu\text{-porous on balls at diameter }2^{-i-1},\\
 j\in B&\ \Longrightarrow\ Y\text{ is }\nu\text{-porous on lines at diameter }2^j.
 \end{split}
\end{equation}
Neither consecutiveness nor nesting of \(A,B\) is required, and they need not include every porous scale. The Fourier support condition may be read as \(\widehat f=0\) almost everywhere off \(Y\).

\begin{theorem}\label{thm:main}
Fix \(d\ge1\), \(0<\nu<1/4\), and \(a,b\in[0,1]\) with \(a+b>1\). There are constants \(C_0,\beta>0\) depending only on \(d,\nu,a+b-1\) such that whenever \eqref{eq:good} holds and \(|A|\ge aN,\ |B|\ge bN\), one has
\begin{equation}\label{eq:fup}
 \|\one_X f\|_2\le C_0 h_N^\beta\|f\|_2
 \quad\text{for every }f\in L^2(\R^d),\quad \widehat f=0\text{ a.e. on }Y^c .
\end{equation}
Conversely, for every \(a,b\in[0,1]\) with \(a+b\le1\), and each \(d,\nu\) as above, there are compact balls \(X_N\subset[-1,1]^d,\ Y_N\subset[-2^N,2^N]^d\) with the same good-scale cardinality conditions, and nonzero Schwartz \(f_N\) of Fourier support in \(Y_N\), such that \(\|\one_{X_N}f_N\|_2/\|f_N\|_2\) is a fixed positive constant independent of \(N\).
\end{theorem}
The threshold is for a guarantee from the two global scale densities alone, not a classification of all individual pairs or a sharp decay exponent. Some pairs below the threshold may still have substantial matching between their scales.

For context, Cohen \cite{Cohen} proved the higher-dimensional ball/line fractal uncertainty principle, following earlier one-dimensional work of Bourgain and Dyatlov \cite{BD}. Badalucco and Franchi \cite{BF} give a simpler proof based on a single-scale analytic growth estimate and weighted continuation. Their Remark 2.6 explicitly allows a fixed nonconsecutive sequence of frequency scales; their Proposition 1.3 and Section 3 use a changing distance weight and the same original function. We use these prior analytic tools. Dyatlov, Jin and Nonnenmacher \cite[Proposition 2.10]{DJN} (see also \cite[Proposition 6.1]{Vac}) provide a one-dimensional FUP for overlapping reciprocal logarithmic ranges of contiguous porous scales; in particular the one-dimensional contiguous case of a positive overlap deficit is already known. The new density criterion treats arbitrary nonconsecutive global scale sets, including scale arrangements with no long consecutive matched run, and is sharp for the specified information. We also quantify the cost of actual separated matches and of incomplete collections of physical holes. This is not a stronger single-scale analytic theorem or a statement about local pointwise mean porosity.

\section{A flexible separated continuation chain}
We use the following precise input from Badalucco and Franchi \cite[Lemma 2.1]{BF}. There exist \(c,C,H>0\), \(0<\delta<1/16\), depending only on \(d,\nu\), such that if \(S\) is \(\nu\)-porous on lines at one scale \(R\ge4/\nu\) and \(\rho R\ge H\), then every \(g\in L^2\) with \(\operatorname{supp}\widehat g\subset S(1)\), where \(S(1)=\{\xi:\operatorname{dist}(\xi,S)\le1\}\) is the closed unit neighborhood of \(S\), satisfies
\begin{equation}\label{eq:input}
 \|g\|_{L^2(B(y,(1+\delta/2)\rho))}
 \le e^{C\rho R}\|g\|_{L^2(B(y,\rho))}+e^{-c\rho R}\|g\|_2
\end{equation}
for every center \(y\). This is an actual single-scale result; it does not require porosity over an interval of scales. Open holes are disjoint also from the closure of the set (every point of an open hole has a neighborhood in the hole), so closure may be taken when needed for Fourier support.

Fix a physical hole radius \(0<r<1/2\), and put \(\lambda=1+\delta/2\),
\(r_\ell=(1+\sqrt d)\lambda^{-\ell}\), \(\ell\ge0\). Let \(J\) be the first positive index with \(r_J\le r\). Fix \(0<\epsilon<1\).
\begin{lemma}\label{lem:chain}
There is an integer \(m\ge1\), depending only on \(d,\nu,r,\epsilon\), with the following property. Every integer sequence satisfying
\begin{equation}\label{eq:offset}
 u_1\ge m,\qquad u_{\ell+1}-u_\ell\ge m\quad(1\le\ell<J)
\end{equation}
can serve as frequency offsets. If \(S\) is \(\nu\)-porous on lines at all the scales \(2^{u_\ell}\), and \(Q_k=k+[-1/2,1/2)^d\) contains a ball \(U_k=B(x_k,r)\), then for every \(\widehat g\) supported in \(S(1)\),
\begin{equation}\label{eq:chain}
 \|g\|_{L^2(Q_k)}\le
 \exp\left(C\sum_{\ell=1}^J r_\ell2^{u_\ell}\right)
           \|g\|_{L^2(U_k)}+\epsilon\|g\|_2 .
\end{equation}
This holds for every such \(k\), with the same constant regardless of how many cells have holes.
\end{lemma}
\begin{proof}
Choose \(m\) such that \(D=2^m/\lambda>1\), \(C/(D-1)\le c/2\), \(2^m\ge 4/\nu\), and
\[
 r_1 2^m\ge\max\left(H,\frac2c\log(J/\epsilon)\right).
\]
All conditions hold for sufficiently large \(m\). Put \(s_\ell=r_\ell2^{u_\ell}\) and \(P_\ell=e^{C\sum_{j\le\ell}s_j}\), \(P_0=1\). By \eqref{eq:offset}, \(s_{\ell+1}\ge Ds_\ell\), so \(\sum_{j<\ell}s_j\le s_\ell/(D-1)\) and
\[
 P_{\ell-1}e^{-cs_\ell}\le e^{-cs_\ell/2}\le\epsilon/J .
\]
Moreover \(2^{u_\ell}\ge4/\nu,\ s_\ell\ge H\). Apply \eqref{eq:input} at \(\rho=r_\ell,\ R=2^{u_\ell},\ y=x_k\) and multiply by \(P_{\ell-1}\). Since \(\lambda r_\ell=r_{\ell-1}\),
\[
 P_{\ell-1}\|g\|_{B(x_k,r_{\ell-1})}
 \le P_\ell\|g\|_{B(x_k,r_\ell)}+(\epsilon/J)\|g\|_2 .
\]
Chaining the \(J\) inequalities gives the result using \(Q_k\subset B(x_k,r_0)\) and \(B(x_k,r_J)\subset U_k\).
\end{proof}
The source \cite[Remark 2.6]{BF} chooses one fixed sequence of scales; Lemma \ref{lem:chain} gives a uniform separation rule for every admissible sequence, with its actual upper loss.

\section{Weighted continuation in a partial collection of cells}
Let \(F\subset\R^d\) be nonempty, \(w(x)=(1+\operatorname{dist}(x,F))^{-1}\). Let \(\mathcal G\subset\Z^d\), \(D_{\mathcal G}=\bigcup_{k\in\mathcal G} Q_k\), \(U=\bigcup_{k\in\mathcal G}U_k\), where each \(U_k=B(x_k,r)\subset Q_k\). Choose a fixed Schwartz \(\phi\) with Fourier support compactly contained in \(B(0,1/2)\), \(|\phi|\ge1\) on \(Q_0\). For instance take an even nonnegative smooth Fourier bump of integral two in a sufficiently small ball around zero so that \(\cos(2\pi x\cdot\xi)\ge1/2\) on the relevant \(Q_0\) times that support. Write \(\phi_k(x)=\phi(x-k)\), \(w_k=\sup_{Q_k}w\).
For each \(x\), the triangle inequality for distance gives \(w(y)/w(x)\le1+|x-y|\); for \(y\in Q_k\), this is at most \(1+\sqrt d/2+|x-k|\). Hence
\begin{equation}\label{eq:sumweight}
 \sum_{k\in\Z^d}w_k|\phi_k(x)|^2\le C_\phi^2 w(x),
\end{equation}
where \(C_\phi\ge1\) depends only on \(d\) and the fixed \(\phi\), since the lattice translates of a rapidly decreasing function have uniformly bounded sum.

\begin{lemma}\label{lem:partial}
With the frequency offsets of Lemma \ref{lem:chain}, put \(E=\sum_{\ell=1}^Jr_\ell2^{u_\ell}\). If \(\widehat u=0\) almost everywhere outside \(S\), then
\begin{align}
 \left(\int_{D_{\mathcal G}}w|u|^2\right)^{1/2}
 &\le C_\phi e^{CE}\left(\int_U w|u|^2\right)^{1/2}
 +C_\phi\epsilon\left(\int_{\R^d}w|u|^2\right)^{1/2},\label{eq:weighted}\\
 \int_U w|u|^2&\ge C_\phi^{-2}e^{-2CE}
 \left[\left(\int_{D_{\mathcal G}} w|u|^2\right)^{1/2}
        -C_\phi\epsilon\left(\int_{\R^d}w|u|^2\right)^{1/2}\right]_+^2.
 \label{eq:partial}
\end{align}
In particular if every cell is selected and \(\epsilon=1/(2C_\phi)\), then
\begin{equation}\label{eq:all}
 \int_U w|u|^2\ge(4C_\phi^2)^{-1}e^{-2CE}
                 \int_{\R^d}w|u|^2.
\end{equation}
\end{lemma}
\begin{proof}
Apply \eqref{eq:chain} to \(g_k=\phi_k u\). The convolution formula gives \(\widehat{g_k}=\widehat\phi_k*\widehat u\) in \(L^2\), since \(\widehat\phi_k\in L^1\). Its distributional support is contained in
\[
 \overline S+\overline{B(0,1/2)}\subset S(1).
\]
Indeed the sum of a closed set and a compact set is closed, and if \(\xi=s+z\) belongs to this sum, then \(\operatorname{dist}(\xi,S)\le |z|\le1/2\). Thus the closed-neighborhood support hypothesis in \eqref{eq:input} holds without a boundary-measure assumption. The left of \eqref{eq:chain} dominates \(\|u\|_{L^2(Q_k)}\). Multiply the local estimate by \(\sqrt{w_k}\), take the \(\ell^2\)-norm over \(k\in\mathcal G\), and use Minkowski. The cubes are disjoint up to null boundaries, and the hole balls lie in the cubes. The left-hand squared sum bounds \(\int_{D_{\mathcal G}}w|u|^2\) from above. On the right,
\[
 \sum_{k\in\mathcal G}w_k\|\phi_k u\|_{L^2(U_k)}^2
 \le \int_U |u(x)|^2 \sum_k w_k|\phi_k(x)|^2\,dx
 \le C_\phi^2\int_U w|u|^2
\]
by \eqref{eq:sumweight}. The error sum over the entire space is bounded similarly by \(C_\phi^2\int w|u|^2\). All sums over an infinite collection follow by monotone convergence. This gives \eqref{eq:weighted}; rearranging proves \eqref{eq:partial} and the all-cell specialization.
\end{proof}
The all-cell argument is the weighted continuation of \cite[Proposition 1.3]{BF}; here we retain the actual partial-cell mass and dependence on each matched chain.

\section{Simultaneous reciprocal-scale matching}
Take \(r=\nu/4\) and \(\epsilon=1/(2C_\phi)\), and let \(J,m\) be the resulting constants. For a single fixed \(f\) with frequency support in \(Y\) and nonempty \(X\), put
\[
 M(t)=\int_{\R^d}\frac{|f(x)|^2}{1+\operatorname{dist}(x,X)/t}\,dx,\qquad t>0 .
\]
As \(t\) decreases \(M(t)\) is nonincreasing, and
\(\|\one_X f\|_2^2\le M(t)\le\|f\|_2^2\). At a physical index \(i\in A\), \(t=2^{-i}\), suppose \(B\) contains a chain \(j_1,\ldots,j_J\) with
\begin{equation}\label{eq:matching}
 j_1-i\ge m,\qquad j_{\ell+1}-j_\ell\ge m.
\end{equation}
Rescale the same function \(u(x)=t^{d/2}f(tx)\), so
\(\widehat u(\xi)=t^{-d/2}\widehat f(\xi/t)\) is supported on \(S=tY\). This set has line porosity at each \(2^{j_\ell-i}\), by scaling \eqref{eq:good}. Porosity of \(X\) in each physical ball \(B(tk,t/4)\) supplies a hole \(B(tx_k,\nu t/2)\) contained therein. The smaller \(U_k=B(x_k,r)\) lies in \(Q_k\), and for \(x\in tU_k\) the triangle inequality gives
\(\operatorname{dist}(x,X)\ge rt\), since the containing hole has radius \(2rt\). Apply \eqref{eq:all} with \(F=t^{-1}X\) and \(u_\ell=j_\ell-i\), then scale back:
\[
 \int_{\operatorname{dist}(x,X)\ge rt}\frac{|f(x)|^2}{1+\operatorname{dist}(x,X)/t}\,dx
 \ge(4C_\phi^2)^{-1}e^{-2CE_i}M(t),\qquad
 E_i=\sum_{\ell=1}^Jr_\ell2^{j_\ell-i}.
\]
For \(s=\operatorname{dist}(x,X)/t\),
\[
 \frac1{1+s}-\frac1{1+2s}
 =\frac{s}{1+2s}\frac1{1+s}.
\]
For \(s\ge r\), the identity
\[
 \frac{s}{1+2s}-\frac{r}{1+2r}=
 \frac{s-r}{(1+2s)(1+2r)}\ge0
\]
gives the needed lower bound. Subtracting the two weighted integrals and restricting to \(s\ge r\) therefore gives
\begin{align*}
 M(t)-M(t/2)
 &=\int\frac{s}{1+2s}\frac{|f(x)|^2}{1+s}\,dx\\
 &\ge\frac{r}{1+2r}\int_{\operatorname{dist}(x,X)\ge rt}
        \frac{|f(x)|^2}{1+\operatorname{dist}(x,X)/t}\,dx\\
 &\ge\frac{r e^{-2CE_i}}{(1+2r)4C_\phi^2}M(t).
\end{align*}
Thus
\begin{equation}\label{eq:contraction}
 M(t/2)\le (1-\kappa_0 e^{-2CE_i})M(t),
 \qquad \kappa_0=\frac{r}{(1+2r)4C_\phi^2}\in(0,1).
\end{equation}
No successive cutoff of \(f\) is used. For indices without a match, the monotonicity of \(M\) still holds, regardless of porosity.

Choose \(j_1\) the least element of \(B\) at least \(i+m\), then \(j_{\ell+1}\) the least at least \(j_\ell+m\), as long as they exist. Inductively each greedy choice is no larger than the corresponding element of any other feasible chain, so feasibility is equivalent to successful greedy selection of \(J\) indices, and the greedy chain minimizes the displayed cost \(E_i\). This assertion concerns the estimate \eqref{eq:contraction}, not the optimal Fourier norm.

Let \(A_*\subset A\) consist of indices with feasible chains, and use those greedy costs. The following quantitative refinement of Theorem \ref{thm:main} follows immediately by multiplying \eqref{eq:contraction}.
\begin{proposition}\label{prop:survival}
For every pair \eqref{eq:good}, with no density hypothesis,
\begin{equation}\label{eq:survival}
 \|\one_X f\|_2\le
 \prod_{i\in A_*}(1-\kappa_0 e^{-2CE_i})^{1/2}\,\|f\|_2
 \le \exp\left(-\frac{\kappa_0}{2}\sum_{i\in A_*}e^{-2CE_i}\right)\|f\|_2 .
\end{equation}
\end{proposition}
To verify the product, define \(\gamma_i=1-\kappa_0 e^{-2CE_i}\) if \(i\in A_*\) and \(\gamma_i=1\) otherwise. Equations \eqref{eq:contraction} and monotonicity give, for every \(i=0,\ldots,N-1\),
\[
 M(2^{-i-1})\le\gamma_i M(2^{-i}).
\]
Induction gives \(M(2^{-k})\le M(1)\prod_{i=0}^{k-1}\gamma_i\) for every \(k\le N\). Since the distance weight equals one on \(X\),
\[
 \|\one_X f\|_2^2\le M(2^{-N})\le
 \|f\|_2^2\prod_{i\in A_*}\gamma_i.
\]
Only the weights change, not the frequency support of the fixed input. The second estimate uses \(\log(1-v)\le -v\) for \(0\le v<1\). Frequency chains at distinct physical scales may share indices, since every contraction holds for the same original \(f\). The empty sum gives no gain.

\begin{proposition}[Partial physical holes]\label{prop:partial}
Let \(0<\epsilon<1\) and choose \(m\) by Lemma \ref{lem:chain} for this \(\epsilon\) and \(r=\nu/4\). Fix a nonzero input \(f\) as above and a scale \(t=2^{-i}\), not necessarily with \(i\in A\). Let \(\mathcal G_i\subset\Z^d\) be any collection of cells for which holes of radius \(\nu t/2\) disjoint from \(X\) exist inside \(B(tk,t/4)\), and define
\[
 \theta_i=\frac{1}{M(t)}
 \int_{tD_{\mathcal G_i}}\frac{|f(x)|^2}{1+\operatorname{dist}(x,X)/t}\,dx.
\]
If \eqref{eq:matching} holds for the chosen \(m\), then
\begin{equation}\label{eq:partialbudget}
 M(t/2)\le
 \left[1-\frac{r}{1+2r}C_\phi^{-2}e^{-2CE_i}
                (\sqrt{\theta_i}-C_\phi\epsilon)_+^2\right]M(t).
\end{equation}
For \(\theta_i\ge\theta_0>0\) and \(\epsilon\le\sqrt{\theta_0}/(2C_\phi)\), the squared positive-part factor is at least \(\theta_0/4\).
\end{proposition}
\begin{proof}
Since \(f\ne0\), \(M(t)>0\), and \(0\le\theta_i\le1\). Take the concentric half-radius balls \(tU_k\) inside the selected holes. In the rescaled variables of Section 4, Lemma \ref{lem:partial} gives
\[
 \int_{tU}\frac{|f(x)|^2}{1+\operatorname{dist}(x,X)/t}\,dx
 \ge C_\phi^{-2}e^{-2CE_i}
           (\sqrt{\theta_i}-C_\phi\epsilon)_+^2 M(t).
\]
Here every \(tU_k\) lies in the set where \(\operatorname{dist}(x,X)\ge rt\). The difference of weights equals \(\frac{s}{1+2s}(1+s)^{-1}\), with \(s=\operatorname{dist}(x,X)/t\); its prefactor is at least \(r/(1+2r)\) on the selected balls. Integrating yields \eqref{eq:partialbudget}. If \(\theta_i\ge\theta_0\) and \(C_\phi\epsilon\le\sqrt{\theta_0}/2\), then \(\sqrt{\theta_i}-C_\phi\epsilon\ge\sqrt{\theta_0}/2\), which proves the claimed uniform factor.
\end{proof}
These contractions may be multiplied for the same fixed input, but the input-specific mass condition is not entailed by a raw proportion of cells or by a pointwise mean porosity property. Proposition \ref{prop:partial} is supplementary and is not required for Theorem \ref{thm:main}.

\section{A finite-window counting criterion}
Put \(K=Jm\). If for an integer \(L\ge1\) one has
\begin{equation}\label{eq:local}
 |B\cap(i,i+L]|\ge K ,
\end{equation}
then the greedy algorithm reaches \(J\) indices with all \(j_\ell\le i+L\). Before its first pick at most \(m-1\) integer sites can be discarded. Each subsequent pick consumes one available index and discards at most \(m-1\) further sites until the next admissible position. If the process ended before \(J\) picks, the total number of available indices would be at most \((m-1)+(J-1)m=K-1\), contrary to \eqref{eq:local}. The cost is at most \(Jr_0 2^L\). Write
\[
 H_L=|\{i\in A:\ |B\cap(i,i+L]|\ge K\}|,\qquad
 q_L=1-\kappa_0\exp(-2CJr_0 2^L)\in(0,1).
\]
Proposition \ref{prop:survival} gives the uniform finite-window estimate
\begin{equation}\label{eq:window}
 \|\one_X f\|_2\le q_L^{H_L/2}\|f\|_2.
\end{equation}
Only actual indices in \(B\) within \(\{0,\ldots,N-1\}\) enter these counts.

\begin{lemma}\label{lem:count}
For any \(A,B\subset\{0,\ldots,N-1\}\),
\begin{equation}\label{eq:count}
 H_L\ge |A|+|B|-N-K\lceil N/L\rceil.
\end{equation}
\end{lemma}
\begin{proof}
Partition the integer range into consecutive blocks of length \(L\), with a possibly shorter last block. Within each block retain all its \(B\)-indices except the last \(K\) ones (discard the entire collection if fewer than \(K\)); denote the union of retained indices by \(B'\subset B\). There are \(\lceil N/L\rceil\) blocks and at most \(K\) indices are discarded per block. Hence
\[
 |B'|\ge |B|-K\lceil N/L\rceil.
\]
Every \(i\in B'\) has at least \(K\) strictly later \(B\)-indices in its own block at distance at most \(L-1\), so it satisfies \eqref{eq:local}. By inclusion--exclusion,
\[
 H_L\ge |A\cap B'|=|A|+|B'|-|A\cup B'|
 \ge |A|+|B|-N-K\lceil N/L\rceil .
\]
This proves \eqref{eq:count}.
\end{proof}
Let \(\eta=a+b-1>0\), choose \(L=\lceil4K/\eta\rceil\). If \(N\ge4K/\eta\) and the two density assumptions hold, then
\[
 H_L\ge \eta N-K(N/L+1)\ge\eta N/2 .
\]
Substitution in \eqref{eq:window} gives
\[
 \|\one_X f\|_2\le q_L^{\eta N/4}\|f\|_2=h_N^\beta\|f\|_2,\qquad
 \beta=-\frac{\eta}{4}\log_2 q_L>0 .
\]
For \(N<4K/\eta\) the trivial bound by \(\|f\|_2\) extends the inequality with a multiplicative constant depending only on \(d,\nu,\eta\). This proves the sufficient part of Theorem \ref{thm:main}. For arbitrary \(0<h\le1/2\), take \(N=\lfloor\log_2(1/h)\rfloor\); the \(N\) listed dyadic scales are in the corresponding physical and frequency ranges, \(h_N<2h\) unless equality. Density counts on those scales give an estimate \(C h^\beta\) after adjusting the constant.

\section{Sharpness of the density threshold}
We construct actual porous sets and bandlimited functions for every \(a+b\le1\). First, for \(0<\nu<1/4\), put \(\ell_\nu=1/2-2\nu>0\), \(C_\nu=2/\ell_\nu\). Every closed ball \(\overline B(0,s)\), \(s>0\), is \(\nu\)-porous on lines (hence on balls) at every diameter \(R\ge C_\nu s\). Indeed in \(B(x,R/2)\) and along a prescribed unit direction \(e\) consider the centers
\[
 z_\pm=x\pm(1/2-\nu)Re.
\]
Both open balls \(B(z_\pm,\nu R)\) lie in the original ball, with centers on the prescribed diameter. Indeed the cross terms cancel exactly:
\[
 \tfrac12(|z_+|^2+|z_-|^2)=|x|^2+(1/2-\nu)^2R^2.
\]
At least one squared norm is no smaller than this average, so at least one satisfies \(|z_\pm|\ge(1/2-\nu)R\). Each point of its hole has norm at least \((1/2-2\nu)R=\ell_\nu R\ge 2s>s\). Thus there is a genuine hole disjoint from the closed ball in every prescribed diameter.

Fix \(c_*>0\) with \(c_*\le1/(2C_\nu)\), \(c_*\le1/2\), independent of \(N\). Let
\[
 T_N=2^{aN},\qquad
 X_N=\overline B(0,c_*/T_N),\qquad
 Y_N=\overline B(0,c_*T_N).
\]
These are inside the stated boxes. For every \(0\le i<N\) with \(i\le aN\), the physical diameter \(2^{-i-1}\ge 2^{-aN}/2\ge C_\nu c_*/T_N\) is porous by the preceding construction. There are at least \(\min(N,\lfloor aN\rfloor+1)\ge\lceil aN\rceil\) such indices. Likewise for \(0\le j<N\) with \(j\ge aN-1\) the frequency diameter \(2^j\ge T_N/2\ge C_\nu c_*T_N\) is line porous. If \(aN\le1\), all \(N\) indices satisfy the frequency condition. If \(aN>1\), the smallest admissible integer is \(\lceil aN-1\rceil\), which belongs to \(\{1,\dots,N-1\}\) since \(aN\le N\). The exact number of qualifying indices in this case is
\[
 N-\lceil aN-1\rceil=N-\lceil aN\rceil+1
 \ge N-\lfloor aN\rfloor=\lceil(1-a)N\rceil.
\]
The inequality uses \(\lceil x\rceil\le\lfloor x\rfloor+1\), and the last identity uses integer \(N\). Therefore in both cases at least \(bN\) frequency indices qualify. This covers equality \(a+b=1\) and both endpoints \(a=0,1\).

Choose a nonzero \(f_0\) whose Fourier transform is smooth, nonnegative, and compactly supported in \(B(0,c_*)\). Then \(f_0\) is Schwartz and \(f_0(0)=\int\widehat f_0>0\); hence
\(\|\one_{\overline B(0,c_*)}f_0\|_2>0\). Put \(f_N(x)=T_N^{d/2}f_0(T_Nx)\). The substitution \(z=T_Nx\) gives
\[
 \widehat f_N(\xi)=T_N^{-d/2}\widehat f_0(\xi/T_N),\qquad
 \int|f_N|^2=\int T_N^d|f_0(T_Nx)|^2dx=\|f_0\|_2^2.
\]
Thus its Fourier support is inside \(Y_N\). Applying the same change of variables to the integral over \(X_N\) gives
\[
 \frac{\|\one_{X_N} f_N\|_2}{\|f_N\|_2}
 =\frac{\|\one_{\overline B(0,c_*)}f_0\|_2}{\|f_0\|_2}>0
\]
independently of \(N\). Thus no uniform decay, let alone a positive power of \(h_N\), can follow from the two stated densities when \(a+b\le1\). This establishes sharpness of Theorem \ref{thm:main} at every \(0<\nu<1/4\) under the actual ball and line definitions.

\section*{Computational supplement}
The analytic input is the cited single-scale growth theorem. All remaining estimates, including actual weighted mass, arbitrary index matching, and the bandlimited dilation obstruction, are proved above. The file \texttt{replay.py} in the accompanying source archive supplies exact finite regression tests of greedy selection, window counts, separation/error constraints and reciprocal-ball geometry; its expected output is \texttt{replay.out}. Run \texttt{python3 replay.py} in the extracted source directory (Python 3 standard library only). These two files are also prepared in the archive's \texttt{anc/} directory for use as ancillary material in a future submission. The tests do not establish the single-scale analytic estimate or an optimal FUP exponent.

\section*{Formalization project}
Lean 4 repository:
\url{https://github.com/alizeisnotalice/PTZ-Lean/tree/main/Papers/a-sharp-density-threshold-for-fractal-uncertainty-on-nonconsecutive-porous-scales}.

\section*{Use of generative AI and author responsibility}
OpenAI ChatGPT assisted with mathematical research, computation, and preparation of this manuscript. The authors take full responsibility for the content of this paper.

\end{document}